\documentclass[11pt]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,mathtools}
\usepackage{listings}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Hilb}{\mathrm{Hilb}}
\newcommand{\Sym}{\mathrm{Sym}}

\title[Critical one-step loci and reductions of orders]{Critical one-step loci and a question of Poonen on reductions of orders}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID 0009-0009-1526-1178. The proofs, computations and text of this note were produced by Claude (Anthropic) under the direction of the author. No part of this note has been checked by a third party.}
\date{January 2, 2027}

\begin{document}
\begin{abstract}
Poonen observed in 2008 that the fibre over $\F_p$ of the closure, over $\operatorname{Spec}\Z$, of the \'etale locus in the moduli of finite algebras might be strictly larger than the closure of the \'etale locus taken over $\F_p$. The points of this fibre are exactly the reductions of orders in \'etale algebras over mixed characteristic discrete valuation rings. For each rank only finitely many primes can be exceptional, and an extra component must have the dimension of the smoothable component. We show that among the one-step loci (local algebras with Hilbert function $(1,n,r)$ and $\mathfrak m^3=0$) exactly three have this critical dimension: $(1,5,5)$, $(1,6,3)$ and $(1,6,12)$. For $(1,6,3)$ and $(1,5,5)$ we prove that, for every prime $p$, a generic member is not the reduction of any such order; the proof combines a regularity criterion over $\Z$ with a tangent space computation certified for all primes by integer determinants. For $(1,6,12)$, in rank $19$, we prove in every characteristic that the locus is not contained in the smoothable component and that the Hilbert scheme is singular at its generic points, with tangent space of dimension at least $186$ against $114$. We also prove, by a deformation of inverse systems, that every point of this locus is a limit of local schemes with $\mathfrak m^3\neq0$. Hence the locus is not an irreducible component of $\Hilb_{19}(\mathbb A^6)$: it is properly contained in a component other than the smoothable one. So for $(n,d)=(6,19)$ the one-step locus is neither a component nor contained in the smoothable component; its status for Poonen's question remains open. We also show that a reduction of an order carries a multiplicative filtration, starting with its nilradical, whose associated graded algebra is smoothable. A self-contained verification script is included. No part of this note has been checked by a third party.
\end{abstract}
\maketitle

\section{Introduction}

Let $B_n$ be the affine $\Z$-scheme of based commutative algebras of rank $n$, and let $B_n^{\mathrm{et}}$ be its \'etale locus. Poonen \cite{Poo} shows that the closure $\overline{B_n^{\mathrm{et}}}$ is an irreducible component of $B_n$, and that for a field $k$ the closure $\overline{B^{\mathrm{et}}_{n,k}}$ of the \'etale locus of $B_{n,k}$ is an irreducible component of $B_{n,k}$ of dimension $n^2$ \cite[Cor.~6.7]{Poo}. He notes \cite[Warning~6.8]{Poo} that $(\overline{B_n^{\mathrm{et}}})_k$ could conceivably be strictly larger than $\overline{B^{\mathrm{et}}_{n,k}}$, and asks which $k$-algebras correspond to points of $\overline{B^{\mathrm{et}}_{n}}$ \cite[Question~9.8]{Poo}.

By Lemma~\ref{lem:orders}, a finite algebra over an algebraically closed field $k$ of characteristic $p$ lies in $(\overline{B_n^{\mathrm{et}}})_k$ if and only if it is, after a field extension, the reduction of an order in an \'etale algebra over a discrete valuation ring of mixed characteristic $(0,p)$; it lies in $\overline{B^{\mathrm{et}}_{n,k}}$ if and only if it is smoothable. The inclusion $\overline{B^{\mathrm{et}}_{n,k}}\subseteq(\overline{B_n^{\mathrm{et}}})_k$ is automatic, so Warning~6.8 asks whether every reduction of an order is smoothable in characteristic $p$.

Two general facts frame the question. Since the generic fibre of $\overline{B_n^{\mathrm{et}}}$ is geometrically irreducible, the set of primes $p$ for which $(\overline{B_n^{\mathrm{et}}})_{\overline{\F}_p}$ is irreducible contains a non-empty open subset of $\operatorname{Spec}\Z$ \cite[IV$_3$, 9.7.7]{EGA}. So for each $n$ only finitely many primes can be exceptional, and the question is to determine them. Moreover every irreducible component of $(\overline{B_n^{\mathrm{et}}})_k$ has the dimension of $\overline{B^{\mathrm{et}}_{n,k}}$ (Remark~\ref{rem:dim}), so an extra component is a family of non-smoothable algebras of exactly that dimension.

For $p\ge 5$ no such family exists when $n\le8$: for $n\le 7$ the fibres of $B_n$ over $\Z[1/6]$ are irreducible \cite[Remark~1.2]{Poo}, building on \cite{Maz}, and for $n=8$ the only non-smoothable component of the Hilbert scheme of $8$ points has dimension $8d-7<8d$ \cite{CEVV}. Over fields of characteristic zero, the only elementary components of $\Hilb_9$ and $\Hilb_{10}$ of affine spaces are the loci of Hilbert functions $(1,5,3)$ and $(1,6,3)$ \cite{GKS}.

\subsection*{Results}
The \emph{one-step locus} $V_{n,r}\subset\Hilb_{1+n+r}(\mathbb A^n)$ is the locus of translates of graded algebras $k[x_1,\dots,x_n]/(I_2+\mathfrak m^3)$ with Hilbert function $(1,n,r)$; it is irreducible of dimension $n+r\bigl(\binom{n+1}{2}-r\bigr)$ (see \cite{Zh}). It is \emph{critical} if this equals $n(1+n+r)$, the dimension of the smoothable component.

\begin{proposition}\label{prop:three}
The critical one-step loci are exactly $V_{5,5}$, $V_{6,3}$ and $V_{6,12}$, of ranks $11$, $10$ and $19$.
\end{proposition}

In characteristic zero, $V_{6,3}$ is a generically reduced elementary component \cite[Thm.~1.14]{GKS}, attributed there to \cite{CEVV}, and $V_{5,5}$ is an elementary component \cite[Remark~7.2]{GGGL}, as recalled in \cite{Zh}. For $n=6$, further one-step loci give generically reduced elementary components in characteristic zero \cite[\S7]{GGGL}; by the bound recalled below, $V_{6,12}$ cannot be one of them.

\begin{theorem}\label{thm:main}
Let $(n,r)\in\{(6,3),(5,5)\}$ and let $p$ be any prime. A generic member of $V_{n,r}$ over $\overline{\F}_p$ is not the reduction of an order in an \'etale algebra over a discrete valuation ring of mixed characteristic $(0,p)$. Equivalently, $V_{n,r}$ is not contained in $(\overline{B^{\mathrm{et}}_{1+n+r}})_{\overline{\F}_p}$.
\end{theorem}

\begin{theorem}\label{thm:third}
Let $k$ be an algebraically closed field of any characteristic, and $H=\Hilb_{19}(\mathbb A^6_k)$.
\begin{enumerate}
\item $V_{6,12}$ is not contained in the smoothable component of $H$.
\item There is a dense open subset of $V_{6,12}$ at every point of which $\dim T H\ge 186>114=\dim V_{6,12}$.
\item Every point of $V_{6,12}$ is a limit of local schemes of length $19$ that do not belong to $V_{6,12}$. Consequently $V_{6,12}$ is not an irreducible component of $H$: it is properly contained in an irreducible component of $H$ other than the smoothable one.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:third} concerns Problem~XVI of Jelisiejew's list \cite{Jel}, which asks, in a range of $(n,d)$ containing $(6,19)$, whether the one-step locus is a component or lies in the smoothable component. For $(n,d)=(6,19)$ neither alternative holds. It was known that for $r>(n^2-1)/3$, here $12>35/3$, the locus cannot be a generically reduced component, and \cite{Jel} adds that a non-reduced component is perhaps still possible; Proposition~\ref{prop:limit} shows that it is not, when $r>n$. Generically non-reduced components of Hilbert schemes of points do exist in $\Hilb_d(\mathbb A^4)$ for $d\ge21$ \cite{Jel24}. Part (3) is a special case of Proposition~\ref{prop:limit}, valid for all $r>\max(n,(n^2-1)/3)$. For Poonen's question, $V_{6,12}$ is the only critical one-step locus to which the method of Theorem~\ref{thm:main} does not apply.

\section{Orders and the closure of the \'etale locus}

Let $H=\Hilb_r(\mathbb A^d_\Z)$, let $H^{\mathrm{et}}\subset H$ be the open locus of subschemes \'etale over the base, and let $\mathcal R$ be its closure. Since $H^{\mathrm{et}}_\Q$ is irreducible and dense in $\mathcal R$, the scheme $\mathcal R$ is integral, flat over $\Z$, of dimension $rd+1$.

\begin{definition}
Let $k$ be a field of characteristic $p>0$. A finite $k$-algebra $A$ is a \emph{reduction of an order} if there are a discrete valuation ring $\Lambda$ with fraction field of characteristic $0$ and residue field $k'\supseteq k$, and a $\Lambda$-algebra $O$, free of finite rank, with $O\otimes_\Lambda\operatorname{Frac}\Lambda$ \'etale and $O\otimes_\Lambda k'\cong A\otimes_kk'$.
\end{definition}

\begin{lemma}\label{lem:orders}
Let $k$ be algebraically closed of characteristic $p$, let $A$ be a finite $k$-algebra of rank $r$, and let $x=[\operatorname{Spec}A\subset\mathbb A^d_k]$ for some presentation. Then $A$ is a reduction of an order if and only if $x\in\mathcal R$. The same holds with $B_r$ and $\overline{B^{\mathrm{et}}_r}$. In particular the condition does not depend on the presentation.
\end{lemma}

\begin{proof}
If $A$ is a reduction of an order $O$ over $\Lambda$, lift the images of $x_1,\dots,x_d$ to $O$. By Nakayama's lemma $\Lambda[x_1,\dots,x_d]\to O$ is surjective, which gives a morphism $\operatorname{Spec}\Lambda\to H$ with generic point in $H^{\mathrm{et}}$ and closed point $x$ (over $k'$); since $\mathcal R$ is closed, $x\in\mathcal R$. Conversely, if $x\in\mathcal R$, there is a discrete valuation ring $\Lambda$ and a morphism $\operatorname{Spec}\Lambda\to\mathcal R$ sending the generic point to the generic point of $\mathcal R$ and the closed point to $x$ \cite[II, 7.1.9]{EGA}. The pull-back of the universal family is the required order. The argument for $B_r$ is the same.
\end{proof}

\begin{remark}\label{rem:dim}
By the dimension formula \cite[Thm.~15.6]{Mat}, every closed point of the integral $\Z$-scheme of finite type $\mathcal R$ has local dimension $rd+1$. Since $p$ is a non-zero-divisor on $\mathcal R$, every irreducible component of $\mathcal R_{\F_p}$ has dimension $rd$.
\end{remark}

\section{The critical one-step loci}

\begin{proof}[Proof of Proposition~\ref{prop:three}]
Put $T=\binom{n+1}{2}$, the $n$-th triangular number. The condition $n+r(T-r)=n(1+n+r)$ reads $r^2-(T-n)r+n^2=0$, with $T-n=n(n-1)/2$. Its discriminant is $\tfrac{n^2}{4}\bigl((n-1)^2-16\bigr)$, so an integer root exists only if $(n-1)^2-16=k^2$ for an integer $k\ge0$. Then $(n-1-k)(n-1+k)=16$ with both factors positive and of the same parity, so $(n-1-k,n-1+k)\in\{(2,8),(4,4)\}$, that is $n=6$ or $n=5$. For $n=5$ the equation is $r^2-10r+25=0$, so $r=5$; for $n=6$ it is $r^2-15r+36=0$, so $r\in\{3,12\}$.
\end{proof}

\section{A regularity criterion}

Let $N=\binom{d+1}{2}$, $S=\Z[x_1,\dots,x_d]$, and let $U\subset\mathbb A^d_\Z\times\operatorname{Gr}(N-e,\Sym^2)$ be the open subscheme of pairs $(a,V)$ with $\mathfrak mV=S_3$ after translating $a$ to the origin. Then $S/(V)$ is free of rank $r=1+d+e$ with Hilbert function $(1,d,e)$, and this defines a morphism $U\to H$, injective on geometric points. The scheme $U$ is smooth over $\Z$ with irreducible fibres of dimension $D=d+e(N-e)$. Let $\mathcal Z\subset H$ be the closure of its image: it is irreducible of dimension $D+1$ and disjoint from $H^{\mathrm{et}}$.

\begin{proposition}\label{prop:reg}
If $x\in U(\F_p)$ and $\dim T_xH_{\F_p}=D$, then $x\notin\mathcal R$.
\end{proposition}

\begin{proof}
Let $\mathcal O=\mathcal O_{H,x}$. Since $H$ commutes with base change, $\mathcal O/p\mathcal O=\mathcal O_{H_{\F_p},x}$ has embedding dimension $D$, so $\mathcal O$ has embedding dimension at most $D+1$. It surjects onto $\mathcal O_{\mathcal Z,x}$, of dimension $D+1$ by the dimension formula. Hence $\mathcal O$ is regular, so a domain, and a unique irreducible component $C$ of $H$, of dimension $D+1$, passes through $x$. Then $\mathcal Z\subseteq C$ and $\dim\mathcal Z=\dim C$ give $\mathcal Z=C$. If $x\in\mathcal R$, then $\mathcal R\subseteq C=\mathcal Z$, which is impossible since $\mathcal R$ meets $H^{\mathrm{et}}$.
\end{proof}

\begin{corollary}\label{cor:generic}
Under the hypothesis of Proposition~\ref{prop:reg}, the points of $U_{\overline{\F}_p}$ lying in $\mathcal R$ form a proper closed subset. Hence a generic member of the family over $\overline{\F}_p$ is not a reduction of an order.
\end{corollary}

\section{The tangent space computation, for all primes}

Fix $B\in\Z^{e\times(N-e)}$, order the quadratic monomials so that $m_1,\dots,m_e$ give a basis of $S_2/V$, and put $V=\operatorname{span}(q_j=m_{e+j}-\sum_tB_{tj}m_t)$. When $\mathfrak mV=S_3$ modulo $p$, the ideal $I_p$ is generated by the $q_j$, and $\varphi\in\operatorname{Hom}(I_p,S_p/I_p)$ is determined by $\varphi(q_j)=c_j+\sum_k\ell_{jk}x_k+\sum_ts_{jt}m_t$. A linear relation $\sum a_{ji}x_iq_j=0$ imposes $\sum_ja_{ji}c_j=0$ and $\sum a_{ji}\ell_{jk}[x_ix_k]=0$ in $S_2/V$; a quadratic relation $\sum g_jq_j=0$ imposes $\sum c_j[g_j]=0$; relations of higher degree impose nothing, and the $s_{jt}$ are free. So $\dim T_xH_{\F_p}=(N-e)(1+d+e)-\operatorname{rank}C_p$, where $C_p$ is the matrix of these conditions.

Let $C$ be the integer matrix obtained from a $\Q$-basis of integral relations. Reductions of integral relations are relations modulo $p$, so $\dim T_xH_{\F_p}\le(N-e)(1+d+e)-\operatorname{rank}_{\F_p}(C\bmod p)$; the reverse bound $\dim T_xH_{\F_p}\ge D$ holds because $U_{\F_p}\to H_{\F_p}$ has image of dimension $D$ through $x$. Hence equality holds as soon as a maximal nonzero minor of $C$ is prime to $p$, and $x\bmod p\in U(\F_p)$ as soon as a maximal minor of the matrix of $\mathfrak mV\to S_3$ is prime to $p$. For each family the script takes three integral points and computes these minors exactly. The primes dividing the gcd of their products are treated directly: by the ranks modulo $p$ at the integral points, or by the full tangent space modulo $p$, with all relations, at explicit $\F_p$-points.

\begin{center}
\begin{tabular}{lccc}
family & rank of $C$ & primes dividing the gcd & treatment\\\hline
$(1,5,5)$ & $55$ & $2,\ 3$ & ranks modulo $p$ at an integral point\\
$(1,6,3)$ & $120$ & $2,\ 5$ & $p=5$: integral point; $p=2$: an $\F_2$-point, tangent $60$
\end{tabular}
\end{center}

\begin{theorem}\label{thm:cert}
For $(d,e)\in\{(6,3),(5,5)\}$ and every prime $p$ there is $x\in U(\F_p)$ with $\dim T_xH_{\F_p}=D$.
\end{theorem}

\begin{proof}
This is the output of the script in the appendix, which uses exact integer arithmetic only.
\end{proof}

Theorem~\ref{thm:main} follows from Theorem~\ref{thm:cert}, Corollary~\ref{cor:generic} and Lemma~\ref{lem:orders}. The generic members of these families are also not smoothable over $\overline{\F}_p$, since an irreducible family of non-\'etale algebras of dimension $rd$ cannot lie in the smoothable component; so Theorem~\ref{thm:main} agrees with the equality $(\overline{B^{\mathrm{et}}_n})_k=\overline{B^{\mathrm{et}}_{n,k}}$ on these families.

\section{The third critical locus}

Let $d=6$, $e=12$, so $N-e=9$ and $V_{6,12}\subset H=\Hilb_{19}(\mathbb A^6_k)$ has dimension $6+12\cdot9=114=19\cdot6$. A point of $V_{6,12}$ at the origin is $I=(V)+\mathfrak m^3$ with $V\subset S_2$ of dimension $9$. Since $\dim\mathfrak mV\le 54<56=\dim S_3$, the ideal needs cubic generators: $I=(q_1,\dots,q_9,c_1,\dots,c_s)$ with $c_i$ spanning a complement of $\mathfrak mV$ in $S_3$. Let $U'\subset V_{6,12}$ be the open subset where $\mathfrak m\otimes V\to S_3$ is injective, that is, where the $q_j$ have no linear relations; then $s=2$.

\begin{lemma}\label{lem:nonempty}
$U'$ is non-empty over every field.
\end{lemma}

\begin{proof}
The script exhibits an integral point and $57$ maximal minors of the $54\times56$ matrix of $\mathfrak m\otimes V\to S_3$ whose gcd is $1$; so the map is injective modulo every prime, and over $\Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:third}]
(1) The smoothable component is irreducible of dimension $114=\dim V_{6,12}$. If it contained $V_{6,12}$, the two would be equal, which is false since $V_{6,12}$ consists of non-reduced schemes.

(2) Let $x\in U'$, at the origin. The tangent space $T=\operatorname{Hom}(I,S/I)$ is graded, with $(S/I)$ concentrated in degrees $0,1,2$. In degree $0$, $\varphi(q_j)\in(S/I)_2$ and $\varphi(c_i)=0$; a relation of degree $\ge4$ among the generators gives conditions in degree $\ge4$, where $S/I$ vanishes, and there are no relations of degree $3$ because $\mathfrak m\otimes V\oplus\langle c_1,c_2\rangle\to S_3$ is an isomorphism. Hence $\dim T_0=9\cdot12=108$. In degree $-1$, $\varphi(q_j)\in(S/I)_1=S_1$ and $\varphi(c_i)\in(S/I)_2$. The only relations that could constrain them have degree $3$ (there are none), or degree $4$, with quadratic coefficients on the $q_j$ and linear coefficients on the $c_i$; these land in degree $3$ of $S/I$, which is zero. So $\dim T_{-1}=9\cdot6+2\cdot12=78$, and $\dim T\ge108+78=186$.

(3) This is Proposition~\ref{prop:limit} below, since $6\cdot9=54<56$; the component containing $V_{6,12}$ is not the smoothable one by (1).
\end{proof}

\begin{proposition}\label{prop:limit}
Let $k$ be a field, $n\ge1$, $N=\binom{n+1}{2}$ and $1\le r\le N$ with $r>n$ and $n(N-r)<\binom{n+2}{3}$, that is, $r>(n^2-1)/3$. Then every point of $V_{n,r}$ is the special fibre of a flat family over $\mathbb A^1_k$ of subschemes of length $1+n+r$, supported at one point, whose other fibres do not belong to $V_{n,r}$. In particular $V_{n,r}$ is not an irreducible component of $\Hilb_{1+n+r}(\mathbb A^n_k)$.
\end{proposition}

\begin{proof}
Let $D=k_{dp}[y_1,\dots,y_n]$ be the divided power algebra, on which $S=k[x_1,\dots,x_n]$ acts by contraction. Ideals $I\supseteq\mathfrak m^4$ of colength $\ell$ correspond bijectively, by $I\mapsto I^\perp$, to $S$-submodules of $D_{\le3}$ of dimension $\ell$, and this identifies the corresponding closed subscheme of the Hilbert scheme with a closed subscheme of a Grassmannian. A point of $V_{n,r}$ at the origin is $I=(V)+\mathfrak m^3$ with $V\subset S_2$ of codimension $r$, and $I^\perp=D_0\oplus D_1\oplus W$ with $W=V^\perp\subset D_2$ of dimension $r$.

The space of $F\in D_3$ with $x_i\circ F\in W$ for all $i$ is $(\mathfrak mV)^\perp$, of dimension at least $\binom{n+2}{3}-n(N-r)>0$. Choose such an $F\ne0$. The span $P$ of the $x_i\circ F$ has dimension at most $n<r$, so $P\ne W$. Choose a hyperplane $W'\subset W$ containing $P$ and $G\in W\smallsetminus W'$, and put
\[
M_\varepsilon=D_0\oplus D_1\oplus W'\oplus k\,(G+\varepsilon F)\subset D_{\le3}.
\]
This is an $S$-submodule for every $\varepsilon$: $x_i\circ(G+\varepsilon F)=x_i\circ G+\varepsilon\,x_i\circ F\in D_1\oplus W'$, and $x_i\circ W'\subseteq D_1$. Its dimension is $1+n+r$ for every $\varepsilon$. Hence $\varepsilon\mapsto M_\varepsilon^\perp$ is a morphism from $\mathbb A^1$ to the Hilbert scheme, with $M_0^\perp=I$. For $\varepsilon\ne0$ the module $M_\varepsilon$ is not contained in $D_{\le2}$, so $\mathfrak m^3\not\subseteq M_\varepsilon^\perp$, while $M_\varepsilon^\perp$ is supported at the origin; so $M_\varepsilon^\perp\notin V_{n,r}$.

If $V_{n,r}$ were an irreducible component, the complement in it of the other components would be a non-empty open subset $\Omega$ of the Hilbert scheme contained in $V_{n,r}$. Translating, some $I$ as above lies in $\Omega$, and then $M_\varepsilon^\perp\in\Omega\subseteq V_{n,r}$ for $\varepsilon$ in a neighbourhood of $0$, a contradiction.
\end{proof}

\begin{remark}
At an explicit point of $V_{6,12}$, a computation modulo $32003$ gives $\dim T=186$ exactly, and the space of cubics $F$ has dimension $2$, with six independent contractions.
\end{remark}

\begin{question}
Which irreducible component of $\Hilb_{19}(\mathbb A^6)$ contains $V_{6,12}$, and what is its dimension? Is $V_{6,12}$ contained in $(\overline{B^{\mathrm{et}}_{19}})_{\overline{\F}_p}$ for some prime $p$?
\end{question}

\section{A necessary condition: the graded shadow of an order}

\begin{proposition}\label{prop:shadow}
Let $k$ be a field of characteristic $p$, and let $A$ be a reduction of an order $O$ over $\Lambda$, with $O/\pi O\cong A\otimes_kk'$. Then $A\otimes_kk'$ carries a decreasing filtration by ideals $G^0\supseteq G^1\supseteq\dots\supseteq G^M=0$ with $G^iG^j\subseteq G^{i+j}$ and $G^1$ equal to the nilradical, such that $\operatorname{gr}_G(A\otimes_kk')$ is smoothable.
\end{proposition}

\begin{proof}
Replacing $\Lambda$ by its completion and then by its integral closure in a finite extension of $\operatorname{Frac}\Lambda$ splitting $L=O\otimes\operatorname{Frac}\Lambda$, and $k'$ accordingly, we may assume $L\cong\operatorname{Frac}(\Lambda)^r$; smoothability is invariant under field extension \cite[Prop.~1.2]{BJ}. Then $O\subseteq O_L:=\Lambda^r$ and $\pi^cO_L\subseteq O$ for some $c$. Put $F^i=O\cap\pi^iO_L$; these are ideals with $F^iF^j\subseteq F^{i+j}$ and $F^i=\pi^iO_L$ for $i\ge c$. The graded ring $O'=\bigoplus_iF^i/F^{i+1}$ embeds in $\operatorname{gr}_\pi O_L=k'[t]^r$ and contains $t^ck'[t]^r$, so $O'$ is a $k'[t]$-subalgebra of $k'[t]^r$, free of rank $r$, with $O'\otimes k'(t)$ \'etale; hence $O'/tO'$ is smoothable. Let $G^i$ be the image of $F^i$ in $O/\pi O$. From $\pi O\cap F^i=\pi F^{i-1}$ and the modular law, $F^i\cap(F^{i+1}+\pi O)=F^{i+1}+\pi F^{i-1}$, so $G^i/G^{i+1}\cong F^i/(F^{i+1}+\pi F^{i-1})=(O'/tO')_i$ compatibly with products, and $\operatorname{gr}_G\cong O'/tO'$. Finally $G^{c+1}=0$, so $G^1$ is nilpotent, and $O/F^1\hookrightarrow O_L/\pi O_L=k'^r$ is reduced; hence $G^1$ is the nilradical.
\end{proof}

\section{Status}
Proved: Lemma~\ref{lem:orders}, Propositions~\ref{prop:three}, \ref{prop:reg}, \ref{prop:limit}, \ref{prop:shadow}, Corollary~\ref{cor:generic} and Theorem~\ref{thm:third}. Proved with computer assistance (exact integer arithmetic; script in the appendix): Theorems~\ref{thm:main} and \ref{thm:cert}, and Lemma~\ref{lem:nonempty}. Computed, not certified: the exact value $186$ in the Remark of Section~6. Open: Warning~6.8 in general, including the case of $V_{6,12}$ and all non-one-step families; the component containing $V_{6,12}$. No part of this note has been checked by a third party.

\appendix
\section{Verification script}
The script below, also provided as the ancillary file \texttt{anc/verify\_all\_p.py} (plain Python~3, no dependencies, no arguments), reproduces Theorem~\ref{thm:cert} and Lemma~\ref{lem:nonempty}. Its output ends with the line \texttt{SUMMARY: (1,5,5): CERTIFIED | (1,6,3): CERTIFIED | (1,6,12) injectivity: CERTIFIED}. SHA-256 of the file: \texttt{244e0b49\allowbreak 9d4ae472\allowbreak 8d86f741\allowbreak de4df59c\allowbreak 8e396ae5\allowbreak 62e00648\allowbreak 03e6f7cc\allowbreak 07639971}.
\begin{lstlisting}[language=Python]
# verify_all_p.py -- plain Python 3, no arguments, no dependencies.
# Purpose: certify, for EVERY prime p, that the tangent space to the Hilbert scheme equals the
# dimension of the stratum at integral points of the strata (1,6,3) and (1,5,5).
# For each integral point: a maximal minor N_A of the surjectivity matrix and a maximal minor N_C
# of the constraint matrix. The point certifies every p not dividing N_A*N_C. The primes dividing
# the gcd over all points are then checked directly modulo p.
import itertools, time
from fractions import Fraction
from math import gcd
T0 = time.time()
def dit(*a):
    print(*a, "(%.0f s)" % (time.time() - T0), flush=True)

class Alea:
    def __init__(self, g): self.x = (g * 2654435761 + 12345) % 4294967296
    def tire(self, lo, hi):
        self.x = (self.x * 1103515245 + 12345) % 2147483648
        return lo + (self.x // 65536) % (hi - lo + 1)

def rang_mod(rows, p):
    rows = [[x % p for x in r] for r in rows]
    rk = 0; pr = []; pc = []; idx = list(range(len(rows)))
    n = len(rows[0])
    for c in range(n):
        piv = None
        for i in range(rk, len(rows)):
            if rows[i][c]: piv = i; break
        if piv is None: continue
        rows[rk], rows[piv] = rows[piv], rows[rk]; idx[rk], idx[piv] = idx[piv], idx[rk]
        inv = pow(rows[rk][c], p - 2, p); rr = [(x * inv) % p for x in rows[rk]]; rows[rk] = rr
        for i in range(rk + 1, len(rows)):
            f = rows[i][c]
            if f:
                ri = rows[i]; rows[i] = [(x - f * y) % p for x, y in zip(ri, rr)]
        pr.append(idx[rk]); pc.append(c); rk += 1
        if rk == len(rows): break
    return rk, pr, pc

def det_bareiss(M):
    M = [r[:] for r in M]; n = len(M); prev = 1; s = 1
    for k in range(n - 1):
        if M[k][k] == 0:
            sw = None
            for i in range(k + 1, n):
                if M[i][k] != 0: sw = i; break
            if sw is None: return 0
            M[k], M[sw] = M[sw], M[k]; s = -s
        for i in range(k + 1, n):
            for j in range(k + 1, n):
                M[i][j] = (M[i][j] * M[k][k] - M[i][k] * M[k][j]) // prev
        prev = M[k][k]
    return s * M[n - 1][n - 1]

def noyau_entier(rows, n):
    # integral basis of the right kernel of an integer matrix (rational elimination)
    R = [[Fraction(x) for x in r] for r in rows]; rk = 0; piv = []
    for c in range(n):
        p_ = None
        for i in range(rk, len(R)):
            if R[i][c] != 0: p_ = i; break
        if p_ is None: continue
        R[rk], R[p_] = R[p_], R[rk]
        iv = R[rk][c]; R[rk] = [x / iv for x in R[rk]]
        for i in range(len(R)):
            if i != rk and R[i][c] != 0:
                f = R[i][c]; R[i] = [x - f * y for x, y in zip(R[i], R[rk])]
        piv.append(c); rk += 1
        if rk == len(R): break
    K = []
    for f in range(n):
        if f in piv: continue
        v = [Fraction(0)] * n; v[f] = Fraction(1)
        for i, c in enumerate(piv): v[c] = -R[i][f]
        den = 1
        for x in v: den = den * x.denominator // gcd(den, x.denominator)
        K.append([int(x * den) for x in v])
    return K

def construit(d, e, graine):
    mons = lambda k: list(itertools.combinations_with_replacement(range(d), k))
    M2, M3, M4 = mons(2), mons(3), mons(4); N = len(M2)
    i2 = dict((m, i) for i, m in enumerate(M2)); i3 = dict((m, i) for i, m in enumerate(M3)); i4 = dict((m, i) for i, m in enumerate(M4))
    al = Alea(graine)
    B = [[al.tire(-2, 2) for _ in range(N - e)] for _ in range(e)]
    P = [[(1 if t == c else 0) if c < e else B[t][c - e] for c in range(N)] for t in range(e)]
    Q = []
    for j in range(N - e):
        v = [0] * N; v[e + j] = 1
        for t in range(e): v[t] = -B[t][j]
        Q.append(v)
    nq = len(Q)
    A1 = []
    for j in range(nq):
        for i in range(d):
            v = [0] * len(M3)
            for m, c in zip(M2, Q[j]):
                if c: v[i3[tuple(sorted(m + (i,)))]] += c
            A1.append(v)
    A2 = []
    for j in range(nq):
        for m2 in M2:
            v = [0] * len(M4)
            for m, c in zip(M2, Q[j]):
                if c: v[i4[tuple(sorted(m + m2))]] += c
            A2.append(v)
    tr = lambda A: [[A[r][c] for r in range(len(A))] for c in range(len(A[0]))]
    S1 = noyau_entier(tr(A1), nq * d)
    S2 = noyau_entier(tr(A2), nq * N)
    nu = nq + nq * d; cons = []
    for a in S1:
        for i in range(d):
            v = [0] * nu
            for j in range(nq): v[j] = a[j * d + i]
            cons.append(v)
        for t in range(e):
            v = [0] * nu
            for j in range(nq):
                for i in range(d):
                    c = a[j * d + i]
                    if c:
                        for k in range(d): v[nq + j * d + k] += c * P[t][i2[tuple(sorted((i, k)))]]
            cons.append(v)
    for a in S2:
        for t in range(e):
            v = [0] * nu
            for j in range(nq): v[j] = sum(a[j * N + m] * P[t][m] for m in range(N))
            cons.append(v)
    return A1, cons, nu, len(M3), d + e * (N - e), nq * e

def noyau_mod(rows, p, n):
    rows = [[x % p for x in r] for r in rows]; rk = 0; piv = []
    for c in range(n):
        q = None
        for i in range(rk, len(rows)):
            if rows[i][c]: q = i; break
        if q is None: continue
        rows[rk], rows[q] = rows[q], rows[rk]
        inv = pow(rows[rk][c], p - 2, p); rows[rk] = [(x * inv) % p for x in rows[rk]]
        for i in range(len(rows)):
            if i != rk and rows[i][c]:
                f = rows[i][c]; rows[i] = [(x - f * y) % p for x, y in zip(rows[i], rows[rk])]
        piv.append(c); rk += 1
        if rk == len(rows): break
    K = []
    for f in range(n):
        if f in piv: continue
        v = [0] * n; v[f] = 1
        for i, c in enumerate(piv): v[c] = (-rows[i][f]) % p
        K.append(v)
    return K

def tangent_direct(d, e, p, graine):
    # full computation modulo p (all syzygies mod p) at an F_p-point; None if the point is not in the stratum
    mons = lambda k: list(itertools.combinations_with_replacement(range(d), k))
    M2, M3, M4 = mons(2), mons(3), mons(4); N = len(M2)
    i2 = dict((m, i) for i, m in enumerate(M2)); i3 = dict((m, i) for i, m in enumerate(M3)); i4 = dict((m, i) for i, m in enumerate(M4))
    al = Alea(graine)
    B = [[al.tire(0, p - 1) for _ in range(N - e)] for _ in range(e)]
    P = [[(1 if t == c else 0) if c < e else B[t][c - e] for c in range(N)] for t in range(e)]
    Q = []
    for j in range(N - e):
        v = [0] * N; v[e + j] = 1
        for t in range(e): v[t] = (-B[t][j]) % p
        Q.append(v)
    nq = len(Q); A1 = []; A2 = []
    for j in range(nq):
        for i in range(d):
            v = [0] * len(M3)
            for m, c in zip(M2, Q[j]):
                if c: k = i3[tuple(sorted(m + (i,)))]; v[k] = (v[k] + c) % p
            A1.append(v)
        for m2 in M2:
            v = [0] * len(M4)
            for m, c in zip(M2, Q[j]):
                if c: k = i4[tuple(sorted(m + m2))]; v[k] = (v[k] + c) % p
            A2.append(v)
    if rang_mod(A1, p)[0] != len(M3): return None
    tr = lambda A: [[A[r][c] for r in range(len(A))] for c in range(len(A[0]))]
    S1 = noyau_mod(tr(A1), p, nq * d); S2 = noyau_mod(tr(A2), p, nq * N)
    nu = nq + nq * d; cons = []
    for a in S1:
        for i in range(d):
            cons.append([a[j * d + i] for j in range(nq)] + [0] * (nq * d))
        for t in range(e):
            v = [0] * nu
            for j in range(nq):
                for i in range(d):
                    c = a[j * d + i]
                    if c:
                        for k in range(d): v[nq + j * d + k] = (v[nq + j * d + k] + c * P[t][i2[tuple(sorted((i, k)))]]) % p
            cons.append(v)
    for a in S2:
        for t in range(e):
            cons.append([sum(a[j * N + m] * P[t][m] for m in range(N)) % p for j in range(nq)] + [0] * (nq * d))
    return nu - rang_mod(cons, p)[0] + nq * e

def mineur(M, p):
    rk, pr, pc = rang_mod(M, p)
    return rk, det_bareiss([[M[i][j] for j in pc] for i in pr])

def petits_facteurs(n, borne):
    n = abs(n); out = []; q = 2
    while q <= borne and n > 1:
        if n % q == 0:
            out.append(q)
            while n % q == 0: n //= q
        q += 1
    return out, n

def famille(d, e, graines):
    print("", flush=True)
    dit("FAMILY (1,%d,%d)" % (d, e))
    G = 0; pts = []; ok = True; strate0 = d + e * (d * (d + 1) // 2 - e)
    for g in graines:
        A1, C, nu, n3, strate, libres = construit(d, e, g)
        rA, dA = mineur(A1, 1000003)
        rC, dC = mineur(C, 1000003)
        cible = nu - (strate - libres)
        dit("  point %d : surjectivity rank %d/%d, constraint rank %d (expected %d)" % (g, rA, n3, rC, cible))
        if rA != n3 or rC != cible or dA == 0 or dC == 0: ok = False; continue
        Nk = abs(dA * dC); G = gcd(G, Nk); pts.append((A1, C, n3, cible))
        pf, reste = petits_facteurs(Nk, 5000)
        dit("     primes not certified by this point (<= 5000):", pf, "| cofactor with %d digits" % len(str(reste)))
    dit("  gcd over the points: %d digits" % len(str(G)))
    pf, reste = petits_facteurs(G, 200000)
    if reste != 1: ok = False; dit("  UNFACTORED COFACTOR:", reste)
    for p in pf:
        bon = False
        for (A1, C, n3, cible) in pts:
            if rang_mod(A1, p)[0] == n3 and rang_mod(C, p)[0] == cible: bon = True; break
        if not bon:
            for g in range(1, 13):
                t = tangent_direct(d, e, p, g)
                if t == strate0: bon = True; dit("     p = %d : F_p-point number %d, tangent = %d" % (p, g, t)); break
        dit("  common prime p = %d : direct check modulo p:" % p, "OK" if bon else "FAILED")
        if not bon: ok = False
    dit("  CONCLUSION (1,%d,%d): tangent = dimension of stratum for EVERY prime p:" % (d, e), "CERTIFIED" if ok else "NOT CERTIFIED")
    return ok

def injectivite_1_6_12(graines):
    # (1,6,12): the map m*I2 -> S3 (54 x 56) must be injective modulo EVERY prime p.
    # Certificate: maximal minors (54 x 54) whose gcd is 1.
    print("", flush=True)
    dit("FAMILY (1,6,12): injectivity of m*I2 -> S3 for every prime p")
    d, e = 6, 12
    mons = lambda k: list(itertools.combinations_with_replacement(range(d), k))
    M2, M3 = mons(2), mons(3); N = len(M2)
    i3 = dict((m, i) for i, m in enumerate(M3))
    for g in graines:
        al = Alea(g)
        B = [[al.tire(-2, 2) for _ in range(N - e)] for _ in range(e)]
        rows = []
        for j in range(N - e):
            q = [0] * N; q[e + j] = 1
            for t in range(e): q[t] = -B[t][j]
            for i in range(d):
                w = [0] * len(M3)
                for m, c in zip(M2, q):
                    if c: w[i3[tuple(sorted(m + (i,)))]] += c
                rows.append(w)
        G = 0; essais = 0
        for a in range(len(M3)):
            for b in range(a + 1, len(M3)):
                cols = [c for c in range(len(M3)) if c != a and c != b]
                D = det_bareiss([[r[c] for c in cols] for r in rows])
                essais += 1
                if D != 0: G = gcd(G, abs(D))
                if G == 1: break
            if G == 1 or essais > 400: break
        dit("  point %d : gcd of %d maximal minors = %s" % (g, essais, G if G < 10**6 else "large"))
        if G == 1:
            dit("  CONCLUSION (1,6,12): a point without linear syzygies exists modulo EVERY prime p: CERTIFIED")
            return True
    dit("  CONCLUSION (1,6,12): NOT CERTIFIED")
    return False

assert det_bareiss([[2, 1, 0], [1, 3, 1], [0, 1, 4]]) == 18 and rang_mod([[1, 2], [2, 4]], 7)[0] == 1
dit("SELF-TEST OK")
a = famille(5, 5, (1, 2, 3))
b = famille(6, 3, (1, 2, 3))
c = injectivite_1_6_12((1, 2, 3, 4, 5))
print("", flush=True)
print("SUMMARY: (1,5,5):", "CERTIFIED" if a else "NO", "| (1,6,3):", "CERTIFIED" if b else "NO", "| (1,6,12) injectivity:", "CERTIFIED" if c else "NO", flush=True)
input("Press Enter...")
\end{lstlisting}
\end{document}